\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}
\usepackage{caption}
\usepackage{placeins}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\definecolor{Blue}{HTML}{285F91}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\cx}{\preceq_{\rm cx}}

\newcommand{\Law}{\mathcal L}
\newcommand{\KL}{D}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\med}{med}
\DeclareMathOperator{\diag}{diag}

\hypersetup{pdftitle={Quantum query separations near the Gaussian endpoint and exact counting for Forrelation},pdfauthor={Eren Ercan}}
\title[Forrelation]{Quantum query separations near the Gaussian endpoint and exact counting for Forrelation}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We construct sign distributions with Gaussian convex-order scale approaching $\sqrt{\pi/2}$ for which estimating a quantum acceptance probability to fixed accuracy takes nearly linearly many classical queries. We then study the succinct input model. With one quadratic phase fixed, an affine rescaling of circuit-described Forrelation is a $\#\mathrm P$-complete counting function. The two problems distinguish approximation from exact evaluation under a compact description.
\end{abstract}
\maketitle
\tableofcontents
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{I. Convex order and query complexity}}\begin{center}\large\bfseries I. Convex order and query complexity\end{center}\nopagebreak\label{partI}

\medskip
\begin{center}
\refstepcounter{table}\label{tab:results}
\small\textsc{Table \thetable.} Principal results and their proofs.
\end{center}
\noindent
In this table, $M$ is the number of input bits and $0<\alpha<1$ is fixed.
All query separations use fixed approximation accuracy and failure probability.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.15\linewidth}@{}}
\toprule
Input law or construction & Conclusion & Result and proof\\
\midrule
Gaussian slack $O(\log^{-2}M)$ & $O(\log M)$ quantum queries and $\Omega(M^{1-\alpha})$ classical queries; growing independence and entropy rate $\log 2$. & \ref{cor:vanishing}, \S\ref{sec:forrelation}\\[3pt]
The same slack, with vanishing full conditional biases & $O(\log^3 M)$ quantum queries and the same nearly linear classical lower bound. & \ref{cor:vanishing}, \S\ref{sec:forrelation}\\[3pt]
Every original input law & Parity encoding preserves distributional query lower bounds at any positive Gaussian slack. & \ref{thm:universal}, \ref{thm:regular-encoding}\\[3pt]
Every oracle experiment & One channel preserves classical transcript laws and approximates quantum output channels with arbitrary reference systems. & \ref{thm:oracle-experiments}, \ref{lem:complete-hybrid}\\[3pt]
The Gaussian endpoint & The sign law is the uniform cube. & \ref{prop:endpoint}\\[3pt]
Walsh moment domination & The uniform-cube approximation tree transfers to the dependent law. & \ref{prop:moment-transfer}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Main results}
\label{sec:results}

Write $G_n\sim N(0,I_n)$ and let $U_n$ be uniform on $\{-1,1\}^n$.
For integrable random vectors, $X\cx Y$ means
$\E f(X)\le\E f(Y)$ for every finite convex function $f$, with an
infinite expectation on the right permitted. By the martingale
characterization of convex order, this is equivalent to a coupling with
$\E[Y\mid X]=X$. Throughout the paper logarithms are natural and
\[
                         \kappa=\sqrt{\pi/2}.
\]
We say that a sign law is $t$-wise independent when each marginal on at
most $t$ coordinates is uniform. Central symmetry means invariance under
simultaneous negation of every coordinate.

A quantum acceptance probability $p:\{-1,1\}^n\to[0,1]$ is the
probability of a designated outcome of a quantum oracle algorithm.
We use the phase oracle $O_x|i\rangle=x_i|i\rangle$ together with the
fixed reference address $x_0=1$, so that phase and coherent bit access use
the usual single-query convention. If the algorithm uses $q$ phase queries,
$p$ is a multilinear polynomial
of degree at most $2q$. For a law $\mu$, let
$R_\mu(p;a,\delta)$ denote the smallest worst-case number of bit queries
of a randomized classical algorithm $A$ satisfying
\begin{equation}\label{eq:approximation}
 \Pp_{X\sim\mu,A}(|A(X)-p(X)|>a)\le\delta.
\end{equation}
Classical output values may be clipped to $[0,1]$. The task is to
approximate a well-defined acceptance probability on the whole cube;
all statements below use this distributional task.

Bansal, Lovett and Sinha prove a uniform-cube bound
$O(q^6a^{-3}\log^2(2/\delta))$ and an extension involving the
min-entropy deficit of the input law \cite{BLS}. The Gaussian endpoint is rigid: a sign law dominated by $\kappa G_n$ is $U_n$
\cite[Gaussian endpoint discussion and entropy results]{Ercan}.
The next corollary describes how the query complexity changes above this endpoint.

\begin{corollary}[Nearly linear separation at vanishing Gaussian slack]\label{index:corollary-27001}
\label{cor:vanishing}
Fix $0<\alpha<1$. There are arbitrarily large
dimensions $M$, full-support centrally symmetric $\Omega(\log M)$-wise independent
laws $\nu_M$, and quantum acceptance probabilities $P_M$ such that
\begin{align}
 \nu_M&\cx\kappa\bigl(1+O(\log^{-2}M)\bigr)G_M,
                         \label{eq:vanish-gaussian}\\
 \KL(\nu_M\Vert U_M)/M&=O(\log^{-1}M),
                         \label{eq:vanish-entropy}\\
 Q(P_M)&=O(\log M),\qquad
 R_{\nu_M}(P_M;a_0,\delta_0)=\Omega(M^{1-\alpha}),
                         \label{eq:vanish-query}
\end{align}
where $Q(P_M)$ denotes the number of quantum queries in the constructed
algorithm, and $a_0,\delta_0>0$ are fixed. In this construction
$\nu_M$ is $(2Q(P_M)-1)$-wise independent and fails to be
$2Q(P_M)$-wise independent. The constructed count $Q(P_M)$ is
also the minimum for a quantum algorithm whose acceptance probability is $P_M$.
One can additionally require every single-site conditional bias to be
$O(\log^{-1}M)$. With that requirement the construction uses
$O(\log^3M)$ quantum queries and has entropy deficit per bit
$O(\log^{-3}M)$, while retaining the growing independence order,
the Gaussian scale and the nearly linear classical lower bound.
\end{corollary}

The entropy conclusion is $H(\nu_M)/M\to\log 2$; the total entropy
deficit may grow with $M$. All approximation parameters stay fixed along
the sequence. The construction and its query costs are shown in
Figure~\ref{fig:flagship-query}.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,
 share/.style={circle,draw=Blue,line width=.65pt,minimum size=6.5mm,inner sep=0pt},
 last/.style={share,draw=Coral,fill=Coral!8},
 prod/.style={circle,draw=Teal,fill=Teal!8,minimum size=7mm,inner sep=0pt},
 every path/.style={line width=.65pt}]
\node[anchor=west,font=\bfseries] at (0,1.95)
 {One input bit becomes three noisy parity blocks};
\node[anchor=west] at (0,1.35)
 {$x_i=+1$,\quad $b=4$,\quad $L=3$};
\node[Blue] at (3.55,.85) {three fair shares};
\node[Coral] at (6.7,.85) {final share};
\draw[decorate,decoration={brace,amplitude=3pt},Blue]
 (2.1,.48)--(5.05,.48);
\node at (8.72,.85) {product};
\node at (11.55,.85) {majority};
\foreach \yy/\ell in {0/1,-.9/2,-1.8/3}{
 \node[anchor=west] at (0,\yy) {block $\ell$};
 \draw[->,gray!65] (7.12,\yy)--(8.26,\yy);
}
\foreach \xx/\sign in {2.3/+,3.55/-,4.8/+}{\node[share] at (\xx,0) {$\sign$};}
\node[last] at (6.7,0) {$-$};
\foreach \xx/\sign in {2.3/-,3.55/-,4.8/+}{\node[share] at (\xx,-.9) {$\sign$};}
\node[last] at (6.7,-.9) {$+$};
\foreach \xx/\sign in {2.3/+,3.55/-,4.8/-}{\node[share] at (\xx,-1.8) {$\sign$};}
\node[last] at (6.7,-1.8) {$-$};
\node[prod] (p1) at (8.72,0) {$+$};
\node[prod] (p2) at (8.72,-.9) {$+$};
\node[prod,draw=Coral,fill=Coral!8] (p3) at (8.72,-1.8) {$-$};
\node[prod,minimum size=9mm] (dec) at (11.55,-.9) {$+$};
\draw[->,Teal] (p1)--(dec);
\draw[->,Teal] (p2)--(dec);
\draw[->,Coral] (p3)--(dec);
\node[anchor=north,align=center] at (11.55,-1.7)
 {$d_i(W)=x_i$\\in this outcome};
\draw[decorate,decoration={brace,amplitude=4pt,mirror},Blue]
 (1.95,-2.38)--(5.15,-2.38);
\node[anchor=west,Blue] at (0,-3.33)
 {$s<b:\quad \Pr(W_{i\ell,1:s}=w\mid x)=2^{-s}$};
\node[anchor=north,align=center,Coral] at (6.7,-2.45)
 {query $x_i$\\only on completion};
\node[anchor=east] at (13.3,-3.33)
 {$\Pr(d_i(W)\ne x_i\mid x)\le e^{-L\theta^2/2}$};
\draw[gray!45] (0,-3.9)--(13.3,-3.9);
\node[anchor=west,font=\bfseries] at (0,-4.35) {One encoding, every experiment};
\node[anchor=west] at (0,-5.1)
 {$\displaystyle \Pr(W=w\mid x)=2^{-bLn}
       \prod_{i,\ell}\left(1+\theta x_i\prod_{j=1}^b w_{i\ell j}\right)$};
\node[anchor=west,text=Blue] at (0,-6.0)
 {Classical transcripts};
\node[anchor=west] at (5.1,-6.0)
 {$D\text{ share queries}\quad\longmapsto\quad
            \lfloor D/b\rfloor\text{ input queries}$};
\node[anchor=west,text=Teal] at (0,-6.68)
 {Quantum output channels};
\node[anchor=west] at (5.1,-6.68)
 {$q\quad\longmapsto\quad2bLq,
       \qquad \|\text{error}\|_\diamond\le4q e^{-L\theta^2/4}$};
\draw[gray!45] (0,-7.2)--(13.3,-7.2);
\node[anchor=west] at (0,-7.75)
 {$\displaystyle W\preceq_{\rm cx}s_bG,\qquad
       \frac{s_b}{\sqrt{\pi/2}}-1\sim\frac{\pi}{2b^2}$};
\node[anchor=east,align=right] at (13.3,-7.75)
 {every input law\quad$\cdot$\quad every $L,\theta$};
\end{tikzpicture}
\caption{The parity encoding behind the query separation. Each row is
uniform subject to its product $x_i\zeta_{i\ell}$, where the independent
noise signs have mean $\theta\in(0,1)$. Every proper subset of a row is
fair. A classical simulator therefore waits until a row is completed
before reading $x_i$. A quantum procedure computes the majority coherently
and uncomputes its workspace. The lower formulas hold for all even $b$,
odd $L$, and input laws on $n$ signs; the diamond bound includes arbitrary
reference systems. Increasing $b$ approaches the Gaussian endpoint while
preserving the query problem.}
\label{fig:flagship-query}\label{fig:encoding}
\end{figure}

\begin{theorem}[Universal encoding with constant query overhead]\label{index:theorem-27001}
\label{thm:universal}
Fix $\eta>0$ and an integer $t\ge1$. Choose an even integer $b>t$
satisfying
\begin{equation}\label{eq:b-choice}
                         b^2\ge\frac{\pi(1+\eta)}{2\eta}.
\end{equation}
For every law $\mu$ on $n$ signs and every $q$-query acceptance
probability $p$, there are a law $\nu$ on $M=bn$ signs and a
$bq$-query acceptance probability $P$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2.1em]
\item $\nu$ has full support, is centrally symmetric, is
$(b-1)$-wise independent, and satisfies
$\nu\cx(1+\eta)\kappa G_M$.
\item For every $0<a,\delta<1$,
\begin{equation}\label{eq:constant-reduction}
             R_\nu(P;a,\delta/2)\ge bR_\mu(p;a,\delta).
\end{equation}
\item $\KL(\nu\Vert U_M)\le\tfrac12\KL(\mu\Vert U_n)$, so
the entropy deficit per encoded bit is at most $\log2/(2b)$.
\end{enumerate}
The least admissible even $b$ is $O(t+\eta^{-1/2}+1)$.
\end{theorem}

The sharper Gaussian bound in the proof is $s_bG_M$, where
\begin{equation}\label{eq:parity-scale-intro}
 s_b=\left(\sqrt{2/\pi}-\frac1b\E\min_{i\le b}|G_i|\right)^{-1},
 \qquad \frac{s_b}{\kappa}-1\sim\frac{\pi}{2b^2}.
\end{equation}
The parity-class comparison was proved in \cite{Ercan}.
Lemma~\ref{lem:parity} includes its proof. The decisive property is that
every parity label has the same Gaussian reference. We can therefore
mix the labels according to an arbitrary input law without changing
that reference.

\begin{theorem}[Universal encoding with nearly fair conditionals]\label{index:theorem-27002}
\label{thm:regular-encoding}
Fix $\eta,t,b$ as in Theorem~\ref{thm:universal}, and fix any
$0<\theta<1$.
Let $\mu$ be any law on $n$ signs, let $p$ be a $q$-query quantum
acceptance probability with $q\ge1$, and let $0<a,\delta<1$.
Let $L$ be an odd integer satisfying
\begin{equation}\label{eq:L-choice}
             L\ge4\theta^{-2}\log\frac{16q}{a\delta},
             \qquad M=bLn.
\end{equation}
There are a law $\nu$ on $M$ signs and a quantum acceptance probability
$P$ with the following properties:
\begin{enumerate}[label=(\roman*),leftmargin=2.1em]
\item $\nu$ has full support, is centrally symmetric, and is
$(b-1)$-wise independent.
\item $\nu\cx(1+\eta)\kappa G_M$.
\item For every coordinate $j$ and every assignment of the other
coordinates,
\begin{equation}\label{eq:conditional-bias}
          |\E_\nu[W_j\mid W_{-j}]|\le\theta.
\end{equation}
\item $P$ uses at most $2bLq$ quantum queries, and
\begin{equation}\label{eq:classical-reduction}
 R_\nu(P;a/2,\delta/2)\ge bR_\mu(p;a,\delta).
\end{equation}
\item With $h(u)=-u\log u-(1-u)\log(1-u)$,
\begin{equation}\label{eq:entropy}
 \frac{\KL(\nu\Vert U_M)}M
       \le\frac{\log2-h((1+\theta)/2)}b=O(\theta^2/b).
\end{equation}
Moreover, with $H_\infty(\nu)=-\log\max_w\nu(w)$,
$M\log2-H_\infty(\nu)\le(M/b)\log(1+\theta)$.
\end{enumerate}
The least admissible odd $L$ is
$O(\theta^{-2}\log(2q/(a\delta)))$. The Gaussian comparison is
$s_bG_M$, independently of $\theta,L$ and $\mu$.
\end{theorem}

The law $\mu$ can be biased, singular, or supported on an arbitrary
promise set. The encoded law is obtained by a randomized channel, and
its quantum target is the acceptance probability $P(W)=p(d(W))$ of an
explicit decoder $d$. The decoder defines the target on the whole encoded cube, including
points reached from several original inputs.

\subsection{One encoding for all oracle experiments}

The channel used in Theorem~\ref{thm:regular-encoding} is selected from
$b,L,\theta$ before the target algorithm is chosen. Its reduction preserves
the full classical transcript and the final quantum channel. This stronger
form permits quantum side information, adaptive intermediate operations and
an arbitrary terminal measurement.

For a fixed $q$-query procedure, let $\mathcal A_x$ be its channel from an
arbitrary quantum input register to its complete output when the oracle
string is $x$. Classical records may be retained in orthogonal output
registers. The diamond norm measures trace-norm error with an arbitrary
reference system attached to that input. Conditional on $x$, the encoding
randomness is independent of this quantum input and reference.

\begin{theorem}[Encoding oracle experiments]\label{index:theorem-27003}\label{thm:oracle-experiments}
Fix an even block size $b\ge2$, an odd $L\ge1$, and $0<\theta<1$.
There is one randomized encoding $E:x\mapsto W$ and one deterministic
decoder $d$ on $bLn$ signs with the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=2.1em]
\item For every classical algorithm making at most $D$ queries to $W$,
there is an algorithm making at most $\lfloor D/b\rfloor$ queries to $x$
that outputs a simulated encoded-query transcript with the same
conditional distribution as the original transcript, for each fixed $x$.
\item Every $q$-query quantum channel $\mathcal A_x$ has a decoded
implementation using at most $2bLq$ queries to $W$, and
\begin{equation}\label{eq:complete-hybrid}
 \sup_x\left\|
  \mathbb E_{W\mid x}\mathcal A_{d(W)}-\mathcal A_x
 \right\|_\diamond
 \le4q\exp(-L\theta^2/4).
\end{equation}
The same bound holds after adjoining any reference system and retaining
every adaptive classical outcome of the procedure.
\item For every original law $\mu$, its encoded law $E\mu$ has full
support, central symmetry and uniform marginals through order $b-1$.
It is dominated in convex order by $s_bG_{bLn}$, every single-site
conditional bias is at most $\theta$, and its entropy and min-entropy
deficits obey Theorem~\ref{thm:regular-encoding}.
\end{enumerate}
For $q\ge1$ and $\varepsilon>0$,
$L\ge4\theta^{-2}\log(4q/\varepsilon)$ makes the diamond
error at most $\varepsilon$; for $q=0$ the error is zero.
The encoding works simultaneously for an
arbitrary family of original input laws and for every procedure with the
specified query bound.
\end{theorem}

The equality of transcript laws in part (i) is pointwise in the original
input. It therefore applies to every decision problem or statistical model
carried by that input. Part (ii) retains quantum outputs and their later
tests. Both conclusions use the same coefficient kernel
\eqref{eq:kernel}; only the permitted queries differ.

\begin{theorem}[Nearly linear lower bounds at every positive slack]\label{index:theorem-27004}
\label{thm:fixed-slack}
Let $k\ge2$ be even and let $\eta>0$. For $N$ a power of two there are
full-support, centrally symmetric, $(k-1)$-wise independent laws
$\nu_{k,N}$ on $kN$ signs such that
\[
 \nu_{k,N}\cx(1+\eta)\kappa G_{kN}.
\]
There is a $k/2$-query acceptance probability $p_{k,N}$ and constants
$a_{k,\eta},\delta_{k,\eta}>0$, independent of $N$, for which
\begin{equation}\label{eq:fixed-slack-lower}
 R_{\nu_{k,N}}(p_{k,N};a_{k,\eta},\delta_{k,\eta})
       =\Omega_{k,\eta}\left(\frac{N^{1-1/k}}{\log(kN)}\right).
\end{equation}
Thus the hard law has uniform marginals through order
$2q-1$, where $q=k/2$ is its quantum query count.
\end{theorem}

The accuracy and failure constants here depend on $k,\eta$.
Corollary~\ref{cor:vanishing} instead fixes them along a sequence whose
Gaussian slack tends to zero.

\section{Gaussian comparison for parity classes and sign noise}
\label{sec:comparison}

The sharp parity comparison from \cite{Ercan} is the principal input to
the universal reductions. We give its proof and a finite bound so that
all parameter choices are explicit.

\begin{lemma}[Optimal Gaussian reference for a parity class]\label{index:lemma-27001}
\label{lem:parity}
Let $b\ge2$, $a_* =\sqrt{2/\pi}$,
$m_b=\E\min_{i\le b}|G_i|$, and
$s_b=(a_*-m_b/b)^{-1}$. The uniform law on either parity class
of $\{-1,1\}^b$ is dominated by $s_bG_b$. This is the optimal scalar
for each class. Moreover
\begin{equation}\label{eq:parity-finite}
 \frac{s_b}{\kappa}-1\le\frac{\pi}{2b^2-\pi},\qquad
 \frac{s_b}{\kappa}-1\sim\frac{\pi}{2b^2}.
\end{equation}
Every probability mixture of products of such parity-class laws on
disjoint blocks is dominated by the same product Gaussian $s_bG$.
\end{lemma}
\begin{proof}
For the positive-parity class, maximize $\langle G,c\rangle$ over
its codewords. Take the Gaussian signs and, when their parity is wrong,
flip the coordinate of smallest absolute value. Ties have probability
zero. Multiplication by codewords preserves the Gaussian law and acts
transitively on the decoder cells. Coordinate permutations preserve
the cell of the all-positive codeword. Consequently the output $Q$
is uniform and $\E[G\mid Q]=\lambda Q$, with
\[
 b\lambda=\E\langle G,Q\rangle=ba_*-m_b.
\]
The last equality uses independence of signs and magnitudes: wrong
parity has probability $1/2$ and costs twice the smallest magnitude.
Conditional Jensen gives $Q\cx s_bG_b$. The support function
$h(g)=\max_c\langle g,c\rangle$ equals $b$ on every codeword and has
Gaussian expectation $ba_*-m_b$, proving sharpness. A coordinate
reflection gives the other parity class.

For the bound, put $A(u)=\Pp(|G_1|>u)$. The difference
$e^{-a_*u}-A(u)$ vanishes at zero and at infinity; its derivative is
$a_*(e^{-u^2/2}-e^{-a_*u})$, which changes sign once from positive
to negative. Therefore $A(u)\le e^{-a_*u}$ and
$m_b=\int_0^\infty A(u)^b\,du\le1/(a_*b)$.
Inversion gives the inequality in \eqref{eq:parity-finite}.
Also $A(u)=1-a_*u+O(u^3)$ at zero. After the substitution $u=v/b$,
dominated convergence, with dominating function $e^{-a_*v}$, gives
$bm_b\to1/a_*$. This proves the asymptotic.

For any fixed vector of parity labels, take the product of the
martingale couplings on its disjoint blocks. The Gaussian marginal is
$s_bG$ for every label vector. Averaging over an arbitrary distribution
of labels preserves that same reference.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{27-parity-gaussian.pdf}
\caption{The parity decoder and its Gaussian scale.
In panel (a), the decoder chooses the nearer positive-parity vertex.
The square marks in the two cells are their conditional Gaussian
means; scaling by $s_2=\sqrt\pi$ sends them to the selected vertices.
Panel (b) plots the defining integral for $s_b$, together with the
proved upper bound and asymptotic. The numerical quadrature in the
plot is used only for illustration. The comparison and the constant
$\pi/2$ are proved in Lemma~\ref{lem:parity}.}
\label{fig:gaussian}
\end{figure}

The scalar comparison below will also be useful for the direct
Forrelation construction.

\Needspace{12\baselineskip}
\begin{lemma}[Sharp centered Bernoulli comparison]\label{index:lemma-27002}
\label{lem:scalar}
Let $B$ be Bernoulli with mean $u\in(0,1)$. Write $\varphi,\Phi$ for
the standard normal density and distribution function. Then
\[
 B-u\cx\frac{u(1-u)}{\varphi(\Phi^{-1}(u))}G_1,
 \qquad
 \frac{u(1-u)}{\varphi(\Phi^{-1}(u))}\le\sqrt{\pi/8}.
\]
The displayed Gaussian scale is optimal. Consequently, for a sign
$\xi$ with mean $\rho\in[0,1)$,
\begin{equation}\label{eq:sharp-sign-scale}
 \xi-\rho\cx c(\rho)G_1,\qquad
 c(\rho)=\frac{1-\rho^2}
 {2\varphi(\Phi^{-1}((1+\rho)/2))}\le\kappa.
\end{equation}
\end{lemma}
\begin{proof}
Let $z=\Phi^{-1}(1-u)$ and take $B=\ind_{\{G_1>z\}}$.
Integration gives $\E[G_1\ind_{\{G_1>z\}}]=\varphi(z)$.
Scaling therefore makes the conditional mean given $B$ equal to
$B-u$. Conversely, among all randomized events of Gaussian mass $u$,
the upper tail maximizes the integral of $G_1$. This proves optimality.

For the uniform bound set $a=\varphi(0)$ and
$F(x)=\varphi(x)-4a\Phi(x)\Phi(-x)$ for $x\ge0$. Its derivative is
$F'(x)=\varphi(x)h(x)$, where
\[
 h(x)=4a(2\Phi(x)-1)-x,\qquad
 h'(x)=\frac4\pi e^{-x^2/2}-1.
\]
The derivative $h'$ changes sign once. Since $h(0)=0$ and
$h(x)\to-\infty$, $F$ increases and then decreases to zero from above.
Thus $\varphi(x)\ge4a\Phi(x)\Phi(-x)$, giving the bound. Apply this
to $\xi=2B-1$ for the sign formula.
\end{proof}

\begin{lemma}[Couplings of uniform blocks]\label{index:lemma-27003}
\label{lem:blocks}
If $Z=(Z_1,\ldots,Z_b)$ and each block $Z_j$ is separately uniform on
a sign cube, then, with $m$ the total dimension,
\[
                           Z\cx b\kappa G_m.
\]
The dependence between the blocks is arbitrary.
\end{lemma}
\begin{proof}
Let $\iota_j$ denote the embedding of the $j$th block. Convexity gives
$f(Z)\le b^{-1}\sum_jf(b\iota_j Z_j)$. A uniform sign block is the
conditional expectation of $\kappa G$ given its signs. Replace it by
that Gaussian and add the missing independent centered Gaussian
coordinates, which increases the expectation of a convex function.
This bounds every term by the same expectation $\E f(b\kappa G_m)$.
\end{proof}

Let $T_\rho$ denote independent sign noise: $T_\rho Z$ is the law of
$W_i=Z_i\xi_i$, where the $\xi_i$ are independent signs of mean
$\rho$, independent of $Z$.

\begin{lemma}[Noise and Gaussian convex order]\label{index:lemma-27004}
\label{lem:noise}
If a sign vector $Z$ satisfies $Z\cx C G_m$ and $0\le\rho<1$, then
\begin{equation}\label{eq:noise-gaussian}
 T_\rho Z\cx\sqrt{\rho^2 C^2+c(\rho)^2}\,G_m
             \cx\sqrt{\rho^2 C^2+\kappa^2}\,G_m.
\end{equation}
\end{lemma}
\begin{proof}
Conditional on $Z=z$, the residual coordinates $W_i-\rho z_i$ are
independent centered binary variables. Reflection of
Lemma~\ref{lem:scalar}, and tensorization of convex order for independent
coordinates, give
\[
 \E[f(W)\mid Z=z]\le\E_G f(\rho z+c(\rho)G_m).
\]
The right side is a convex function of $z$. Use $Z\cx CG'_m$ with
$G'_m$ independent of $G_m$, and add the Gaussian covariances.
\end{proof}

For reference, expansion of the scalar formula gives
\[
 c(\rho)=\kappa\left(1-(1-\pi/4)\rho^2+O(\rho^4)\right).
\]
The subsequent reductions use only $c(\rho)\le\kappa$.
The scalar expression remains useful when a specified noise
level is part of the problem.

\begin{proposition}[The rigid endpoint]\label{index:proposition-27001}
\label{prop:endpoint}
If a sign law $\mu$ satisfies $\mu\cx\kappa G_n$, then $\mu=U_n$.
\end{proposition}
\begin{proof}
Choose a martingale coupling with $\E[\kappa G_n\mid Z]=Z$~\cite{Strassen}.
For every coordinate,
$\E|\E[\kappa G_i\mid Z]|=1=\E|\kappa G_i|$.
Equality in conditional Jensen implies $Z_i=\sgn G_i$ almost surely.
The Gaussian signs are independent. This is the endpoint argument
already present in \cite{Ercan}.
\end{proof}

\section{Universal encodings by parity classes}
\label{sec:encoding}

\subsection{Constant query overhead}

For each original coordinate $i$, conditional on $X=x$, independently
choose the $b$ shares uniformly subject to $\prod_jW_{ij}=x_i$.
Denote the resulting law by $\widehat\mu$ and set
\begin{equation}\label{eq:single-encoding}
 \nu=\tfrac12\widehat\mu+\tfrac12U_{bn},\qquad
 d_i(w)=\prod_{j=1}^bw_{ij},\qquad P(w)=p(d(w)).
\end{equation}
Every conditional fibre is a product of parity classes. Thus
Lemma~\ref{lem:parity} gives $\widehat\mu\cx s_bG_{bn}$, and the
same holds after mixing with $U_{bn}\cx\kappa G_{bn}$.
The finite bound in that lemma and \eqref{eq:b-choice} give
$s_b\le(1+\eta)\kappa$. Even $b$ makes every fibre centrally
symmetric. Every marginal on fewer than $b$ coordinates is uniform,
because no parity block is fully exposed. The uniform mixture gives
full support.

One phase query to $d_i(w)$ is implemented by the product of the $b$
phase queries to $w_{i1},\ldots,w_{ib}$. These addresses can be
computed coherently from $i$. Hence $P$ has a $bq$-query algorithm.
For the classical reduction, the parity constraint lets us postpone
an original query until the algorithm completes a block. The exposed
shares of an incomplete block are independent fair signs, even after
conditioning on its label. Figure~\ref{fig:lazy} shows this sampling
rule. First consider a depth-$D$ adaptive algorithm under $\widehat\mu$. Answer the first
$b-1$ distinct queries in each block by independent fair signs. On
the last distinct query in that block, read $X_i$ and choose the
remaining share to make the product $X_i$. Repeated queries return
their stored values. Conditional on every fixed $X=x$, this procedure
generates the uniform parity-fibre responses, in any adaptive
query order. Every original query requires completing a block, so at
most $\lfloor D/b\rfloor$ original bits are read.

An algorithm with failure at most $\delta/2$ under $\nu$ has failure
at most $\delta$ under $\widehat\mu$. In that component $d(W)=X$
with no error. The preceding simulation proves
$R_\nu(P;a,\delta/2)\ge bR_\mu(p;a,\delta)$.
Finally, uniform sampling within fibres gives
\[
 \KL(\widehat\mu\Vert U_{bn})=\KL(\mu\Vert U_n).
\]
Convexity of relative entropy in its first argument gives the claimed
factor $1/2$ for $\nu$. This proves Theorem~\ref{thm:universal}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,x=1cm,y=1cm,
 share/.style={draw=Blue,minimum width=10mm,minimum height=8mm,inner sep=2pt},
 final/.style={share,fill=Teal!14,draw=Teal},
 missing/.style={share,dashed,draw=gray!70}]
\node[anchor=east] at (-.8,0) {block $i$};
\node[anchor=east] at (-.8,-1.35) {block $j$};
\node[anchor=east] at (-.8,-2.7) {block $k$};
\foreach \xx/\v in {0/u_1,1.45/u_2,2.9/u_3}{
  \node[share] at (\xx,0) {$\v$};}
\node[final,text width=22mm] (last) at (4.6,0) {$x_i u_1u_2u_3$};
\foreach \xx/\v in {0/v_1,2.9/v_3}{\node[share] at (\xx,-1.35) {$\v$};}
\node[missing] at (1.45,-1.35) {$?$};
\node[missing] at (4.6,-1.35) {$?$};
\node[share] at (1.45,-2.7) {$w_2$};
\foreach \xx in {0,2.9,4.6}{\node[missing] at (\xx,-2.7) {$?$};}
\node[anchor=west,align=left,text width=43mm] (complete) at (6.1,0)
 {query $X_i$ when the fourth distinct share is requested};
\node[anchor=west,align=left,text width=43mm] at (6.1,-1.35)
 {two exposed shares: no query to $X_j$};
\node[anchor=west,align=left,text width=43mm] at (6.1,-2.7)
 {one exposed share: no query to $X_k$};
\draw[->,Teal] (last.east)--(complete.west);
\draw[decorate,decoration={brace,amplitude=4pt,mirror},Blue]
 (-.6,-3.35)--node[below=6pt,align=center]
 {Every completed block costs $b$ distinct encoded queries.\\
 At most $\lfloor D/b\rfloor$ original bits are read.}(5.5,-3.35);
\end{tikzpicture}
\caption{Lazy sampling for block size four. The order of revealed
shares can be adaptive, and the final share can occupy any position
in its block. A completed block reveals its parity label; every proper
subset remains uniform. In the noisy construction the final share is
$x_i\zeta_{i\ell}$ times the product of the earlier shares.}
\label{fig:lazy}
\end{figure}

\subsection{Nearly fair conditional distributions}

Fix $b,L,\theta$ as in Theorem~\ref{thm:regular-encoding}. For each
original coordinate $i$ and repetition $\ell$, draw an independent
sign $\zeta_{i\ell}$ of mean $\theta$. Conditional on $X$ and these
signs, choose every $b$-tuple $W_{i\ell}$ independently and uniformly
subject to
\begin{equation}\label{eq:shares}
                    \prod_{j=1}^bW_{i\ell j}=X_i\zeta_{i\ell}.
\end{equation}
Thus the noise is imposed on the parity labels themselves. Its
reliability $\theta$ is independent of the block size $b$. Define
\begin{equation}\label{eq:decode}
 d_i(W)=\sgn\left(\sum_{\ell=1}^L
                              \prod_{j=1}^bW_{i\ell j}\right),
 \qquad P(W)=p(d(W)).
\end{equation}
The odd choice of $L$ removes ties. Let $\nu=\Law(W)$ when $X\sim\mu$.

Figure~\ref{fig:flagship-query} shows the decoder for three repetitions
and four shares per repetition.

\subsection{The complete channel and its conditional laws}

\begin{lemma}\label{index:lemma-27005}\label{lem:channel}
For a fixed original string $x$, the encoded channel has conditional probability
\begin{equation}\label{eq:kernel}
 \Pp(W=w\mid X=x)=2^{-M}
  \prod_{i=1}^n\prod_{\ell=1}^L
  \left(1+\theta x_i\prod_{j=1}^b w_{i\ell j}\right).
\end{equation}
It has full support and is invariant under $w\mapsto-w$ when $b$ is
even. Every nonconstant Walsh moment of degree less than $b$ vanishes.
\end{lemma}
\begin{proof}
A uniform parity fibre with label $y$ has probability
$2^{-b}(1+y\prod_jw_j)$. Averaging the label $y=x_i\zeta_{i\ell}$
replaces it by its mean $\theta x_i$. The bundles are independent
given $X$, which proves \eqref{eq:kernel}. Each factor is strictly
positive. Even $b$ gives the symmetry. Any nonempty selection of fewer
than $b$ coordinates leaves at least one selected bundle incomplete;
summing over its unselected coordinates kills that Walsh moment.
\end{proof}

Conditional on all noisy parity labels, the law is a product of
uniform parity classes. Lemma~\ref{lem:parity} therefore gives
\begin{equation}\label{eq:encoded-gaussian}
                       W\cx s_bG_M\cx(1+\eta)\kappa G_M.
\end{equation}
This comparison holds for every $\theta,L$ and $\mu$.

To prove the conditional-bias statement, isolate one coordinate
$W_{i\ell j}$. Given all other bits, the factor from its bundle has the
form $1+\theta X_i a W_{i\ell j}$, where $a\in\{-1,1\}$ is the
product of the other shares. Averaging $X_i$ with its posterior from all
other bundles gives a conditional mean
$\theta a\E[X_i\mid\text{the other bundles}]$, of absolute value
at most $\theta$. The same bound holds after any smaller conditioning
by the tower property.

Conditional on $X$, each bundle is uniform within
each parity fibre and its parity has bias of absolute value $\theta$.
Consequently
\[
 H(W)\ge H(W\mid X)
       =nL\bigl((b-1)\log2+h((1+\theta)/2)\bigr),
\]
which proves \eqref{eq:entropy}. The kernel also bounds every output
atom by $2^{-M}(1+\theta)^{nL}$, giving the min-entropy claim.
Equation~\eqref{eq:conditional-bias} is the established strong
Santha--Vazirani condition with bias parameter $\theta$; see
\cite{GP}. These arguments establish all the distributional
properties in Theorem~\ref{thm:regular-encoding}.

\subsection{Decoding errors and a quantum hybrid estimate}

Given $X$, the products of noisy shares satisfy
\[
 \prod_jW_{i\ell j}=X_i\zeta_{i\ell},\qquad
                         \E\zeta_{i\ell}=\theta.
\]
The $\zeta_{i\ell}$ are independent. Hoeffding's inequality, or the
elementary exponential-moment proof of that inequality, gives
\begin{equation}\label{eq:decoder-error}
 \sup_{x,i}\Pp(d_i(W)\ne x_i\mid X=x)
                  \le e^{-L\theta^2/2}=: \beta.
\end{equation}

\begin{lemma}[Conditional coordinate errors]\label{index:lemma-27006}
\label{lem:hybrid}
Suppose $(X,Y)$ is a coupling of sign strings satisfying
$\sup_{x,i}\Pp(Y_i\ne x_i\mid X=x)\le\beta$.
For every $q$-query acceptance probability $p$,
\begin{equation}\label{eq:hybrid}
                         \E|p(Y)-p(X)|\le4q\sqrt\beta.
\end{equation}
\end{lemma}
\begin{proof}
Fix $X=x$ and write $\psi_j(x)$ for the algorithm's state just before
query $j$ on input $x$. If $\Pi_i$ projects onto the query-register
subspace addressing coordinate $i$, then
\[
 \|(O_Y-O_x)\psi_j(x)\|^2
       =4\sum_{i:Y_i\ne x_i}\|\Pi_i\psi_j(x)\|^2.
\]
Its conditional expectation is at most $4\beta$. Telescoping the two
query computations, using unitarity for the remaining operations, and
then Cauchy--Schwarz, bounds the expected final-state distance by
$2q\sqrt\beta$. The difference between the probabilities of any
projective outcome is at most twice the vector distance. Average over
$X$. This is also the coupling estimate used in \cite{GMNR}.
\end{proof}

\begin{lemma}[Complete conditional-error estimate]\label{index:lemma-27007}\label{lem:complete-hybrid}
Suppose a random decoder $Y$ satisfies
$\sup_{x,i}\Pr(Y_i\ne x_i\mid X=x)\le\beta$.
For every procedure using $q$ oracle queries,
\[
 \sup_x\left\|\mathbb E[\mathcal A_Y\mid X=x]-\mathcal A_x\right\|_\diamond
 \le4q\sqrt\beta.
\]
\end{lemma}
\begin{proof}
Fix $x$ and an arbitrary pure input on the procedure's input register and a
reference. Purify all intermediate operations, retaining the measurement
records and the environment. Let $\psi_j$ be the purified state just before
the $j$th query in the computation using $x$. With $\Pi_i$ the orthogonal
address projections, including the identity on every other register,
\begin{equation}\label{eq:complete-query-step}
 \mathbb E\|(O_Y-O_x)\psi_j\|^2
 =4\sum_i\Pr(Y_i\ne x_i\mid x)\|\Pi_i\psi_j\|^2
 \le4\beta.
\end{equation}
The fixed reference address has no error. Telescoping the $q$ queries and
using Cauchy--Schwarz gives expected final vector distance at most
$2q\sqrt\beta$. The trace distance of the corresponding pure states is
at most twice their vector distance. Taking the partial trace, averaging
over $Y$, and using convexity of the trace norm gives $4q\sqrt\beta$.
This estimate is uniform over the reference and input state, which is
precisely the diamond-norm bound. Intermediate measurements and classical
control have already been included in the purified procedure.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{27-query-weight.pdf}
\caption{The conditional-error bound weights incorrect coordinates by the
query state's address probabilities. In this example, with $0\le\beta\le1/2$, the eight address
weights sum to one. The errors can be fully correlated: with probability
$\beta$ all even addresses are incorrect, with probability $\beta$ all odd
addresses are incorrect, and otherwise none is incorrect. Each coordinate
then has error probability $\beta$, while the expected squared query-state
error is $4\beta$, independently of the number of coordinates. Equation
\eqref{eq:complete-query-step} gives the same conclusion for every state,
reference system and dependence pattern.}
\label{fig:query-weight}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:oracle-experiments}]
Use the encoding kernel \eqref{eq:kernel} and the majority decoder
\eqref{eq:decode}. The proof of Lemma~\ref{lem:channel} and the subsequent
conditional-law calculation establish part (iii) for every $\mu$.
The coordinate error estimate \eqref{eq:decoder-error} is uniform in $x$,
so Lemma~\ref{lem:complete-hybrid} gives \eqref{eq:complete-hybrid}.
Reading and uncomputing the $bL$ shares implements each decoded phase
query in $2bL$ queries, including when its address is in superposition.

For part (i), generate each incomplete block with independent fair
answers. When its last distinct coordinate is requested, query $x_i$ if
it has not yet been read, draw the independent parity noise, and return
the unique share with the prescribed noisy parity. Conditional on each
fixed $x$, this is the entire channel law, for every adaptive order and
every internal random seed of the algorithm. Cache all repeated answers.
At most $\lfloor D/b\rfloor$ blocks can have been completed, so that many
original queries suffice. Keeping the query addresses, answers and random
records proves equality of the full transcript laws. All constructions
are independent of the original input law and the eventual test.
\end{proof}

The choice of $L$ gives $4q\sqrt\beta\le a\delta/4$, so Markov's
inequality implies
\begin{equation}\label{eq:decoding-p-error}
 \Pp(|p(d(W))-p(X)|>a/2)\le\delta/2.
\end{equation}
No union bound over the $n$ coordinates is involved.

\subsection{Both query reductions}

To implement one phase query to $d_i(W)$ coherently, read its $bL$
shares into work registers, reversibly compute the products and their
majority, apply the required phase, and uncompute. At most $2bL$
queries to $W$ suffice. Majority and uncomputation are the standard
robust-query construction; see \cite{BNRW}. Substituting this circuit into the original
algorithm has acceptance probability $P(W)=p(d(W))$
with at most $2bLq$ queries.

Now suppose a randomized classical algorithm estimates $P(W)$ at
accuracy $a/2$ with failure at most $\delta/2$ under $\nu$. Run it on
an original input $X$ by generating the channel lazily. In each bundle,
answer the first $b-1$ distinct queries by independent fair signs.
On the last distinct query, read $X_i$ if necessary, draw the bundle's
independent noise label $\zeta_{i\ell}$, and impose
\eqref{eq:shares}. Repeated queries use the stored response. Conditional
on each $X=x$, this is the channel \eqref{eq:kernel}, including
for adaptive transcripts. Every original bit read requires completing
at least one bundle, so a depth-$D$ encoded algorithm uses at most
$\lfloor D/b\rfloor$ original queries. Combining its guarantee with
\eqref{eq:decoding-p-error} proves \eqref{eq:classical-reduction} and
completes Theorem~\ref{thm:regular-encoding}.

\section{Forrelation consequences}
\label{sec:forrelation}

The universal encoding can be applied to any distributional lower
bound. We use the Bansal--Sinha construction because its classical
exponent approaches one as its fixed query count grows. We also retain
a direct noisy construction, which keeps that original query count.
Let $H$ be the normalized
$N\times N$ Walsh--Hadamard matrix. For $z=(z_1,\ldots,z_k)$ define
\begin{equation}\label{eq:forrelation}
 F_{k,N}(z)=\frac1N z_1^{\mathsf T}H\diag(z_2)H\cdots
                       H\diag(z_{k-1})Hz_k.
\end{equation}
It is homogeneous of degree $k$ and bounded by one in absolute value.
The acceptance probability $p_{k,N}=(1+F_{k,N})/2$ uses
$\lceil k/2\rceil$ queries \cite[Proposition 1.2]{BS}.

\subsection{The external distributional lower bound}

We use the law $P_{k,N}$ defined in Figure 1 of \cite{BS}. In the
notation of that paper, take independent Gaussian pairs~\cite[cf.~Section~4.1]{RT}
$(U_j,V_j)$, $j<k$, each with covariance
$\left(\begin{smallmatrix}I&H\\H&I\end{smallmatrix}\right)$,
and write $\psi=\Phi-1/2$. Independently round to signs with
conditional means
\begin{equation}\label{eq:BS-means}
 \bigl(\psi(U_1),\ \psi(V_1)\odot\psi(U_2),\ldots,
 \psi(V_{k-2})\odot\psi(U_{k-1}),\ \psi(V_{k-1})\bigr).
\end{equation}
Each marginal block is a uniform cube. The proof of their
Theorem 3.1 gives
\begin{equation}\label{eq:BS-gap}
 \E_{P_{k,N}}F_{k,N}\ge32^{-(k-1)},\qquad
 \E_{U_{kN}}F_{k,N}=0.
\end{equation}
Their Theorem 3.2 and Corollary 3.5 imply that any bounded randomized
classical output distinguishing these laws with a fixed positive
expectation gap needs
\begin{equation}\label{eq:BS-lower}
                    \Omega_k(N^{1-1/k}/\log(kN))
\end{equation}
queries, with a constant also depending on that gap.

For precision, their estimates bound the absolute gap of a depth-$d$
tree by
\begin{equation}\label{eq:BS-finite-sum}
 \sum_{\ell=k}^{k(k-1)}
 N^{-\ell(1-1/k)/2}(8k)^{14\ell}
       \bigl((cd)^\ell\log^{\ell-1}(kN)\bigr)^{1/2}.
\end{equation}
Apply the displayed estimate to the output or its complement for
either sign of the gap. For fixed $k$, taking $d$ less than a
sufficiently small constant times $N^{1-1/k}/\log(kN)$ makes this
finite sum smaller than any specified positive gap. This is the
distributional lower bound required below.

\subsection{Independence, symmetry and noise}

\begin{lemma}\label{index:lemma-27008}\label{lem:BS-independence}
$P_{k,N}$ is $(k-1)$-wise independent. If $k$ is even, it is centrally
symmetric.
\end{lemma}
\begin{proof}
For coordinate subsets $S_1,\ldots,S_k$ in the blocks, the Walsh
moment factors, using \eqref{eq:BS-means}, into
\[
 \prod_{j=1}^{k-1}
 \E\left[\prod_{i\in S_j}\psi(U_j(i))
          \prod_{i\in S_{j+1}}\psi(V_j(i))\right].
\]
If one of two adjacent subsets is empty and the other is nonempty, the corresponding
factor is zero, because the coordinates of each Gaussian block are
independent and $\psi$ is centered. A nonzero nonconstant moment must
therefore meet every block, so it has degree at least $k$.

For even $k$, replace the Gaussian pair $(U_j,V_j)$ by
$((-1)^jU_j,(-1)^jV_j)$. Its law is unchanged. Since $\psi$ is odd,
every block in \eqref{eq:BS-means} changes sign, including the last
one. Independent rounding is equivariant under this operation.
\end{proof}

Fix $\rho\in(0,1)$ such that
$\sqrt{1+k^2\rho^2}\le1+\eta$ and set
\begin{equation}\label{eq:direct-law}
        \nu_{k,N}=\tfrac12 U_{kN}+\tfrac12 T_\rho P_{k,N}.
\end{equation}
Its full support, symmetry and independence follow immediately.
The block and noise lemmas give its Gaussian comparison. Homogeneity
gives the expectation gap
\begin{equation}\label{eq:noisy-gap}
 \E_{T_\rho P_{k,N}}p_{k,N}-\E_{U_{kN}}p_{k,N}
       \ge\frac{\rho^k}{2}\,32^{-(k-1)}=:\Delta>0.
\end{equation}
Take $a_{k,\eta}=\delta_{k,\eta}=\Delta/16$.
An estimator with these parameters under the equal mixture has mean
absolute error at most $\Delta/8$. The sum of its errors under the
two components is at most $\Delta/4$, so its expected output has gap
at least $3\Delta/4$. A classical algorithm on the noisy law is
simulated on the original law by caching one independent noise bit
per queried coordinate. Uniform input remains uniform. Equation
\eqref{eq:BS-lower} proves Theorem~\ref{thm:fixed-slack}.

Independent uniform padding extends this construction to every
sufficiently large ambient dimension. Choose the largest power of two
$N$ with $kN\le n$, so $kN>n/2$, and fill the remaining coordinates
with independent fair signs. Padding queries can be answered without an original query in the lower-bound reduction.

\subsection{Fixed accuracy while the Gaussian slack vanishes}

\begin{proof}[Proof of Corollary~\ref{cor:vanishing}]
Choose a fixed even $k>1/\alpha$. On $n=kN$ original bits take
$\mu_n=(U_n+P_{k,N})/2$ and target $p_{k,N}$. Equation
\eqref{eq:BS-gap}, followed by the same expectation-gap argument,
gives fixed accuracy and failure parameters for which the
classical complexity is $\Omega_k(n^{1-1/k}/\log n)$.

Choose an even $b_n=\Theta(\log n)$ and apply
Theorem~\ref{thm:universal} with this block size. Then
$M_n=b_n n=\Theta(n\log n)$ and $Q(P_{M_n})=b_nk/2=O(\log M_n)$.
Lemma~\ref{lem:parity} gives the Gaussian scale
$\kappa(1+O(\log^{-2}n))$, and the entropy deficit per coordinate
is $O(1/b_n)$. The classical lower bound, including the factor $b_n$,
is
\begin{equation}\label{eq:log-query-bound}
 \Omega_k(n^{1-1/k})
 =\Omega_k\left(
       \frac{M_n^{1-1/k}}{\log^{1-1/k}M_n}\right).
\end{equation}
Because $1/k<\alpha$, this is $\Omega(M_n^{1-\alpha})$.

There is a stronger independence statement in this construction.
A nonzero nonconstant Walsh moment of the parity lift must use whole
blocks and corresponds to a nonzero Walsh moment of $\mu_n$.
Lemma~\ref{lem:BS-independence} makes its degree at least $b_nk$.
Mixing with uniform preserves these vanishing moments. The positive
expectation of $F_{k,N}\circ d$, a homogeneous degree-$b_nk$
polynomial, proves failure of independence at that order. This gives the asserted order $2Q(P_{M_n})-1$. The target has multilinear degree $b_nk$, so the polynomial method also forces at
least $b_nk/2$ queries for any quantum algorithm with this acceptance probability. The
constructed query count attains this bound.

For the nearly fair version, use the same $b_n$, set
$\theta_n=1/\log n$, and apply Theorem~\ref{thm:regular-encoding}
with the least odd admissible $L_n$. Since $k,a,\delta$ are fixed,
$L_n=\Theta_k(\log^2 n)$, $M_n=\Theta_k(n\log^3n)$ and
$Q(P_{M_n})=O_k(\log^3M_n)$. The Gaussian comparison depends only
on $b_n$, so it has the same stated scale. The independence order is
at least $b_n-1$, the full conditional bias is at most $\theta_n$,
and the entropy deficit per coordinate is
$O(\theta_n^2/b_n)=O(\log^{-3}M_n)$. The classical lower bound is
\begin{equation}\label{eq:log-cubed-query-bound}
 \Omega_k\left(
       \frac{M_n^{1-1/k}}{\log^{3(1-1/k)}M_n}\right)
                    =\Omega(M_n^{1-\alpha}).
\end{equation}
In both versions the approximation parameters are fixed before $n$
grows, and $\log M_n\sim\log n$.
\end{proof}

\section{Simulation from Walsh moment matrices}
\label{sec:moments}

Polynomial features give a sufficient condition for classical
approximation. The required comparison concerns the squares of
low-degree polynomials, which a Walsh moment matrix records.

For $S\subseteq[n]$, let $\chi_S(x)=\prod_{i\in S}x_i$. Define the
Walsh moment matrix
\begin{equation}\label{eq:moment-matrix}
 M_r(\mu)=\left(\E_\mu\chi_{S\triangle T}\right)_{|S|,|T|\le r}.
\end{equation}
Walsh orthonormality under $U_n$ shows that $M_r(\mu)\preceq B I$
is equivalent to
\begin{equation}\label{eq:quadratic-control}
             \E_\mu Q^2\le B\E_{U_n}Q^2
       \quad\text{for every polynomial $Q$ of degree at most $r$}.
\end{equation}
This condition concerns a lifted polynomial space.

\begin{proposition}[Moment-matrix transfer]\label{index:proposition-27002}
\label{prop:moment-transfer}
There is an absolute constant $C$ with the following property. Let
$p$ be a $q$-query acceptance probability with $q\ge1$, let $B\ge1$,
and let $0<a,\delta<1$. Put
\[
 D=\left\lceil Cq^6 a^{-3}\log^2(2B/\delta)\right\rceil,
 \qquad m=\left\lceil\log_4(4B/\delta)\right\rceil.
\]
If $M_r(\mu)\preceq BI$ for some $r\ge D+2qm$, then a depth-$D$
deterministic tree approximates $p$ under $\mu$ at accuracy $a$ and
failure probability $\delta$.
\end{proposition}
\begin{proof}
We use the certificate-query tree in \cite[proof of Theorem 1.2]{BLS}.
If its certificate cost is $K$, then $K=O(q^2)$. Stop splitting a
node when every unqueried average certificate weight is at most
$\gamma$. Its nontruncated leaves have the uniform-cube tail
\begin{equation}\label{eq:leaf-tail}
 \Pp(|p-\med p|>u\mid\text{leaf})
                  \le2\exp\left(-\frac{cu^3}{K^2\gamma}\right).
\end{equation}
The stopping argument gives expected remaining depth at most
$K/\gamma$ from every node. Truncate at
$D=O((K/\gamma)\log(2B/\delta))$; iterated Markov bounds make
the uniform probability of truncation at most $\delta/(2B)$.

Use the displayed choice of $m\asymp\log(2B/\delta)$ and
$\gamma=c'a^3/(K^2m)$, with a sufficiently small absolute $c'$.
Integrating \eqref{eq:leaf-tail} gives
\[
 \E(|p-\med p|^{2m}\mid\text{leaf})
 \le2(K^2\gamma/c)^{2m/3}\Gamma(1+2m/3)
 \le\frac{\delta}{2B}a^{2m}.
\]
Let $T$ be the leaf-median tree, let $E$ be its truncation event, and
put $Q=(p-T)^m\ind_{E^c}$. On each leaf, powers of its constant
label and its truncation indicator remain functions of that same
depth-$D$ tree. Expanding $Q$ therefore gives a polynomial of degree
at most $D+2qm$. Also $\ind_E$ is a degree-$D$ polynomial and
$\ind_E^2=\ind_E$ on the cube.

Apply \eqref{eq:quadratic-control} to $Q$ and to $\ind_E$. The
truncation probability under $\mu$ is at most $\delta/2$; Markov's
inequality gives at most $\delta/2$ additional failure on $E^c$.
Substitution of $K=O(q^2)$ gives the displayed depth.
\end{proof}

\begin{corollary}[Limited independence]\label{index:corollary-27002}\label{cor:limited-independence}
Every $q$-query acceptance probability has a common depth
$O(q^6a^{-3}\log^2(2/\delta))$ approximating tree for all sufficiently
highly independent sign laws. It suffices that their independence
order be $O(q^6a^{-3}\log^2(2/\delta))$, with a sufficiently large
absolute constant.
\end{corollary}
\begin{proof}
A $2r$-wise independent law has $M_r=I$. Apply
Proposition~\ref{prop:moment-transfer}. The constants can be adjusted
to absorb the term $2qm$. If the required order exceeds $n$, full
independence or the depth-$n$ tree proves the conclusion.
\end{proof}

The transfer applies the cube theorem to the squared error on each leaf.
The hard examples of
Theorem~\ref{thm:fixed-slack} are independent through degree $2q-1$;
the sufficient hypothesis in Corollary~\ref{cor:limited-independence}
has a substantially larger, query-dependent order.

\section{Strongly Rayleigh input laws}
\label{sec:scope}

The parity construction keeps Gaussian convex order and many independent
marginals while transporting arbitrary query problems. A positive
simulation theorem for dependent inputs therefore needs additional
structure that survives conditioning on the observed coordinates.

For a law $\mu$ on $\{0,1\}^n$, put
\[
 g_\mu(z_1,\ldots,z_n)=\sum_{x\in\{0,1\}^n}\mu(x)
                         \prod_{i:x_i=1}z_i.
\]
The law is \emph{strongly Rayleigh} when $g_\mu$ is real stable:
it has no zero with $\operatorname{Im}z_i>0$ for every $i$.
This class includes determinantal measures and uniform spanning-tree
measures, and is closed under conditioning on coordinates
\cite{BBL}. We use the sign representation $(-1)^x$ in the query model.

\begin{research}\label{index:research-27001}\label{q:strong-rayleigh}
Do universal constants $C,c>0$ exist such that every strongly Rayleigh
law $\mu$ and every $q$-query quantum acceptance probability $p$ satisfy
\[
 R_\mu(p;a,\delta)\le
 C\left(\frac{q+1}{a}\right)^c\log^c\frac{2}{\delta}
 \qquad(0<a,\delta<1),
\]
independently of the number of coordinates?
\end{research}

Such a theorem would cover a broad class of dependent random structures
at a cost controlled by the quantum computation and the approximation
parameters. The conditional polynomial moments in
Proposition~\ref{prop:moment-transfer} and the frozen-coordinate coupling
of \cite{BLS} identify two places where real stability could enter.

For a fixed distribution on a constrained signing set, the conditional
laws must come from that same distribution after adaptive observations.
A collection of separately constructed prescribed-mean laws does not by
itself identify these conditionals. Local dynamics also require their own
analysis: the code laws in \cite{Ercan} can mix slowly while their
independence order makes low-query approximation easy by
Corollary~\ref{cor:limited-independence}.

\begingroup
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\setlength{\textfloatsep}{18pt plus 3pt minus 3pt}
\setlength{\floatsep}{15pt plus 2pt minus 2pt}
\captionsetup{font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=false}
\setlist{itemsep=3pt,topsep=5pt}
\renewcommand{\arraystretch}{1.12}
\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\newcommand{\F}{\mathbb F}
\let\E\undefined
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\PP}{\mathrm{PP}}
\newcommand{\BPP}{\mathrm{BPP}}
\newcommand{\BQP}{\mathrm{BQP}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{II. Exact counting for a fixed quadratic phase}}\begin{center}\large\bfseries II. Exact counting for a fixed quadratic phase\end{center}\nopagebreak\label{partII}

\begin{table}[!ht]
\caption{Results for phase circuits. Each algorithm and lower bound uses the access shown in the first column.}
\label{tab:results2}\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule
Input or access & Conclusion & Result\\\midrule
One fixed quadratic phase; second phase a circuit & Strict positivity is $\mathrm{PP}$-complete; affine evaluation is $\#\mathrm P$-complete & \ref{thm:PP}, \ref{cor:counting}\\
Independent Hadamard-test outcomes & At least $2^{2n}/96$ samples for two polynomial-size threshold circuits & \ref{thm:gap}\\
Two quadratic coefficient lists & Evaluation in $O(n^3)$ bit operations & \ref{prop:quadratic}\\
Maiorana--McFarland phase and a circuit & Classical additive estimation with bounded variance & \ref{thm:MM}\\
Digits of the smallest prime factor & A total language equivalent to randomized factoring & \ref{prop:factor}\\
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\section{Counting and strict positivity}

For phases $f,g:\F_2^n\to\{-1,1\}$, define
\begin{equation}\label{eq:phi}
 \Phi(f,g)=2^{-3n/2}\sum_{x,y\in\F_2^n}f(x)(-1)^{x\cdot y}g(y).
\end{equation}
Its absolute value is at most one by Cauchy--Schwarz. The input consists of
$1^n$ and Boolean circuits evaluating the two phases; the unary dimension
makes circuit evaluation and sampling polynomial in the input length.
Malformed inputs are rejected. Write
\[
 L_+=\{(1^n,f,g):\Phi(f,g)>0\}.
\]
The class $\PP$ consists of languages recognized by polynomial-time randomized
machines with acceptance probability greater than $1/2$ on yes-instances
and at most $1/2$ on no-instances.

For even $n\ge2$, fix the phase
\begin{equation}\label{eq:bent}
 f_0(x)=(-1)^{\sum_{j=1}^{n/2}x_{2j-1}x_{2j}}.
\end{equation}
Given a Boolean circuit $C$, put $g_C=f_0(2C-1)$. The Fourier transform of
$f_0$ is a scalar multiple of $f_0$. Multiplication by $g_C$ then cancels
the two copies of $f_0$, leaving the signed truth table $2C-1$.
Figure~\ref{fig:flagship} displays this calculation.

\begin{maintheorem}[Strict positivity]\label{index:maintheorem-27001}\label{thm:PP}
The language $L_+$ is $\PP$-complete under uniform polynomial-time many-one
reductions. Hardness holds with the first phase fixed to $f_0$.
\end{maintheorem}

\begin{maintheorem}[Counting]\label{index:maintheorem-27002}\label{cor:counting}
For even $n\ge2$, the integer-valued function
\[
 A_n(g)=2^{n-1}(1+\Phi(f_0,g))
\]
on phase circuits is $\#\mathrm P$-complete under parsimonious polynomial-time
reductions. For every Boolean circuit $C$ on $n$ variables,
\begin{equation}\label{eq:majority}
 A_n(g_C)=\#\{y:C(y)=1\},\qquad
 \Phi(f_0,g_C)=2\Prb(C(Y)=1)-1.
\end{equation}
Here $Y$ is uniform on $\F_2^n$.
\end{maintheorem}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=west,font=\small\bfseries] at (0,5.85) {The two-bit Fourier calculation};
\node[anchor=west,font=\small\bfseries] at (7.9,5.85) {Cancellation on the truth table};
\node[font=\small] at (3.55,4.45) {$\displaystyle
 \frac12\begin{pmatrix}
 1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\1&-1&-1&1
 \end{pmatrix}
 \begin{pmatrix}1\\1\\1\\-1\end{pmatrix}
 =\begin{pmatrix}1\\1\\1\\-1\end{pmatrix}$};
\node[align=center,font=\small] at (11.3,4.55) {$\displaystyle f_0g_C=\underbrace{f_0^2}_{1}(2C-1)=2C-1$\\[13pt]
 $\displaystyle \Phi(f_0,g_C)=2^{-n}\sum_y(2C(y)-1)$};
\draw[gray!40] (7.4,3.35)--(7.4,6);
\node[anchor=west,font=\small] at (.05,2.9) {$n=4$, ten accepting inputs:};
\foreach \j in {0,...,15} {
 \pgfmathsetmacro{\x}{.35+.88*\j}
 \ifnum\j<10
  \fill[PaleBlue] (\x,1.85) rectangle +(0.78,.65);
  \draw[Blue] (\x,1.85) rectangle +(0.78,.65);
  \node[Blue,font=\small] at (\x+.39,2.175) {$+1$};
 \else
  \fill[PaleOchre] (\x,1.85) rectangle +(0.78,.65);
  \draw[Ochre] (\x,1.85) rectangle +(0.78,.65);
  \node[Ochre,font=\small] at (\x+.39,2.175) {$-1$};
 \fi
}
\node[anchor=west,font=\small] at (.05,1.35) {$\displaystyle A_n(g_C)=\#C^{-1}(1)$};
\node[anchor=east,font=\small] at (14.35,1.35) {$\displaystyle \Phi(f_0,g_C)=2A_n(g_C)/2^n-1$};
\draw[-{Latex},gray] (.35,.5)--(14.4,.5);
\foreach \x/\top/\bot in {.6/0/{-1},7.35/{2^{n-1}}/0,14.1/{2^n}/1} {
 \draw[Ink] (\x,.42)--(\x,.58);
 \node[above,font=\small] at (\x,.58) {$\top$};
 \node[below,font=\small] at (\x,.4) {$\bot$};
}
\fill[Teal] (9.04,.5) circle (2.5pt);
\node[above,font=\small,Teal] at (9.04,.58) {$10$};
\node[below,font=\small,Teal] at (9.04,.4) {$1/4$};
\end{tikzpicture}

\caption{The fixed phase turns forrelation into a count. The two-bit Fourier
identity at left multiplies over the $n/2$ coordinate pairs. At right,
pointwise multiplication cancels the phase and leaves the values $2C(y)-1$.
The sixteen-cell example has ten accepting inputs, so $A_4(g_C)=10$ and
$\Phi(f_0,g_C)=1/4$. The affine scale at the bottom shows why counting and
strict majority retain information at spacing $2^{1-n}$.}
\label{fig:flagship}
\end{figure}
\FloatBarrier

\begin{proof}[Proof of Theorems~\ref{thm:PP} and~\ref{cor:counting}]
The two-bit sum is
\[
 \sum_{u,v\in\F_2}(-1)^{uv+au+bv}=2(-1)^{ab}.
\]
Taking its product over the coordinate pairs and substituting into
\eqref{eq:phi} gives
\[
 \sum_xf_0(x)(-1)^{x\cdot y}=2^{n/2}f_0(y),\qquad
 \Phi(f_0,g)=2^{-n}\sum_yf_0(y)g(y).
\]
Thus $g=g_C$ proves both identities in \eqref{eq:majority}.

For membership in $\PP$, choose uniform independent $x,y$ and accept when
$f(x)(-1)^{x\cdot y}g(y)=1$. The acceptance probability exceeds $1/2$ if
and only if \eqref{eq:phi} is positive. For hardness, unroll a polynomial-time
probabilistic computation into a circuit on its fair random bits. Add an
unused bit if necessary to make their number even, and use $g_C$.
The first identity above preserves the strict majority condition.

For counting membership, guess $y$ and accept if $f_0(y)g(y)=1$:
\[
 A_n(g)=\#\{y:f_0(y)g(y)=1\}.
\]
The choice $g_C$ preserves the number of satisfying assignments. If a circuit
has an odd number of variables, append a variable required to be zero;
additional forced-zero variables handle dimensions below two. These
operations preserve the count and have polynomial size.
\end{proof}

On the fixed-phase family, sampling $f_0(Y)g(Y)$ estimates $\Phi$ with
bounded variance. Strict positivity permits a majority arbitrarily close
to one half. A bounded-error quantum algorithm for all of $L_+$ would
therefore give $\PP\subseteq\BQP$.

Aaronson and Ambainis study forrelation with oracle access to the phase
truth tables \cite{AA2}. Here the circuit descriptions form part of the
input, and the algorithms below use them directly.

\section{Small gaps in compact descriptions}

The matrix coefficient in \eqref{eq:phi} equals the zero-to-zero amplitude of
\[
H^{\otimes n}D_gH^{\otimes n}D_fH^{\otimes n},
\qquad D_f|x\rangle=f(x)|x\rangle.
\]
The standard Hadamard test has a Bernoulli output with mean $(1+\Phi)/2$. Repeating it gives an additive estimate to accuracy $\epsilon$ with $O(\epsilon^{-2}\log(2/\delta))$ samples. Reversible phase-circuit evaluation makes each sample polynomial time in the circuit lengths.

\begin{theorem}\label{index:theorem-27005}\label{thm:gap}
Let $n\ge2$ be even and $N=2^n$. Regard $y\in\F_2^n$ as an integer in $\{0,\ldots,N-1\}$, and define
\[
g_j(y)=f_0(y)(-1)^{\mathbf1_{\{y<j\}}},\qquad0\le j\le N.
\]
The phases have polynomial-size descriptions and
\begin{equation}\label{eq:gaps}
\Phi(f_0,g_j)=1-2j/N.
\end{equation}
For $j=N/2\mp1$, distinguishing the corresponding amplitudes $\pm2/N$ with error at most $1/3$ from independent Hadamard-test outcomes requires at least $N^2/96$ repetitions.
\end{theorem}
\begin{proof}
A comparator with the given threshold $j$ uses $O(n)$ Boolean gates. The fixed-phase identity in the proof of Theorem~\ref{thm:PP} averages a sign negative at $j$ points, giving \eqref{eq:gaps}.

The two outcome laws are Bernoulli with parameters $p_\pm=1/2\pm1/N$. Their relative entropy satisfies
\[
D(\operatorname{Ber}(p_+)\Vert\operatorname{Ber}(p_-))
\le\frac{(p_+-p_-)^2}{p_-(1-p_-)}\le\frac{64}{3N^2}.
\]
The first inequality follows from $D\le\chi^2$; the second uses $N\ge4$. Relative entropy adds over $T$ independent outcomes. A test with error at most $1/3$ on both hypotheses requires total variation at least $1/3$. Pinsker's inequality gives
\[
\frac13\le\sqrt{\frac{32T}{3N^2}},
\]
which is equivalent to the claimed lower bound.
\end{proof}

The threshold $j$ determines the sign by comparison with $N/2$. Theorem~\ref{thm:gap} measures the information in independent Hadamard-test outcomes. The following bound concerns coherent oracle calls.

\begin{proposition}\label{index:proposition-27003}\label{prop:hybrid}
Let $R_\theta$ be a one-qubit rotation oracle. A procedure making $T$ calls, interspersed with fixed unitaries, can distinguish $R_{\theta+\eta}$ from $R_{\theta-\eta}$ with constant bias only if $T=\Omega(1/|\eta|)$.
\end{proposition}
\begin{proof}
The operator norm distance of the two oracles is at most $2|\eta|$. Replace the calls one at a time in the final state. The resulting vector distance is at most $2T|\eta|$, so every measurement probability difference is at most twice that distance. A constant bias gives the conclusion. Ancillas, mixed states and intermediate measurements are handled by purification.
\end{proof}

\section{Classical algorithms for explicit phase families}

\begin{proposition}\label{index:proposition-27004}\label{prop:quadratic}
If $f=(-1)^{q_1}$ and $g=(-1)^{q_2}$, where $q_1,q_2$ are quadratic polynomials over $\F_2$ given by their coefficients, then $\Phi(f,g)$ can be computed in $O(n^3)$ elementary bit operations, with the output represented as zero or a signed power of $\sqrt2$.
\end{proposition}
\begin{proof}
The numerator in \eqref{eq:phi} is the quadratic Gauss sum $\sum_z(-1)^{Q(z)}$ for
\[
Q(x,y)=q_1(x)+x\cdot y+q_2(y).
\]
If a variable occurs only linearly, summing it gives zero when its coefficient is one and a factor two when it is zero. Otherwise choose a quadratic term and write
\[
Q=z_i z_j+z_i a(w)+z_j b(w)+c(w),
\]
where $a,b$ are affine and $c$ is quadratic in the remaining variables. Then
\[
\sum_{z_i,z_j}(-1)^Q=2(-1)^{c(w)+a(w)b(w)}.
\]
The exponent remains quadratic after reducing $w_k^2=w_k$. Eliminate the pair and continue. Each coefficient update costs $O(n^2)$ operations, and there are $O(n)$ eliminations. The final Gauss sum is zero or a signed power of two; multiplication by $2^{-3n/2}$ gives the stated representation.
\end{proof}

\begin{theorem}\label{index:theorem-27006}\label{thm:MM}
Write $n=2m$ and let
\[
f(u,v)=(-1)^{u\cdot\pi(v)+h(v)},
\]
where $\pi:\F_2^m\to\F_2^m$ is any map and $h:\F_2^m\to\F_2$. For every phase $g$,
\begin{equation}\label{eq:MM}
\Phi(f,g)=\E_{V,B}\left[(-1)^{h(V)+V\cdot B}g(\pi(V),B)\right],
\end{equation}
with $V,B$ independent and uniform. If $\pi,h,g$ are efficiently evaluable, then $\Phi$ has a classical additive estimator using $2\epsilon^{-2}\log(2/\delta)$ samples for error at most $\epsilon$ with failure probability at most $\delta$.
\end{theorem}
\begin{proof}
For $y=(a,b)$, sum over $u$ first:
\[
\sum_u(-1)^{u\cdot(\pi(v)+a)}=2^m\mathbf1_{\{a=\pi(v)\}}.
\]
Substitution in \eqref{eq:phi} leaves normalization $2^{-3m}2^m=2^{-2m}$ and gives \eqref{eq:MM}. Its summand lies in $\{-1,1\}$. Hoeffding's inequality bounds the error probability after $T$ samples by $2e^{-T\epsilon^2/2}$.
\end{proof}

When $\pi$ is a permutation, the phase has the usual Maiorana--McFarland bent form. The formula requires only forward evaluation and remains valid for noninjective maps. For a fixed-gap decision, use accuracy smaller than half the promised gap and threshold the estimate.

There is a general representation behind this calculation. With
\[
\widehat f(y)=2^{-n}\sum_x f(x)(-1)^{x\cdot y},
\]
any efficiently sampleable pair $(Y,S)$ satisfying $|S|\le1$ and
\[
\E[S\mathbf1_{\{Y=y\}}]=2^{-n/2}\widehat f(y)
\]
gives the estimator $\Phi(f,g)=\E[Sg(Y)]$. Such a signed representation exists abstractly because Parseval and Cauchy--Schwarz imply
\[
2^{-n/2}\sum_y|\widehat f(y)|\le1.
\]
Assign probability $2^{-n/2}|\widehat f(y)|$ and its sign to each $y$, and assign unused probability to $S=0$. Efficient construction is an additional algorithmic condition; Theorem~\ref{thm:MM} constructs it for the stated family.

\section{A total separation from classical computation}

The bounded-variance formula gives a classical algorithm on the
Maiorana--McFarland family. An unconditional total separation asks for a
family whose circuit descriptions can be recognized efficiently and whose
forrelation has a uniform decision gap.

\begin{research}\label{index:research-27002}\label{que:total-separation}
Is there a polynomial-time decidable family $\mathcal C$ of pairs of phase
circuits such that
\[
 |\Phi(f,g)|\ge\frac13\quad\text{for every }(f,g)\in\mathcal C,
 \qquad
 \{(f,g)\in\mathcal C:\Phi(f,g)>0\}\notin\BPP?
\]
Inputs outside $\mathcal C$ are rejected.
\end{research}

The recognition algorithm and a constant-accuracy Hadamard test would place
this total language in $\BQP$. The question requires a classical time lower
bound for the circuit descriptions themselves.

\appendix
\section{A total arithmetic witness}

For $N\ge2$, let $p_*(N)$ be its smallest prime factor. Define $L_{\rm factor}$ to contain those pairs $(N,j)$ for which the $j$th binary digit of $p_*(N)$ is one. Malformed encodings and positions beyond the bit length of $N$ receive output zero.

\begin{proposition}\label{index:proposition-27005}\label{prop:factor}
The language $L_{\rm factor}$ belongs to $\BQP$. It belongs to $\BPP$ if and only if integer factorization has a uniform randomized polynomial-time algorithm with bounded error.
\end{proposition}
\begin{proof}
Shor's factoring algorithm \cite{Shor}, with amplification, computes the smallest factor and hence the specified digit in quantum polynomial time. A classical randomized factoring algorithm gives the same digit reduction.

Conversely, let $n$ be the original bit length. Amplify a digit algorithm until each answer errs with probability at most $1/(20n^2)$. Query at most $n$ digits to reconstruct the smallest factor. If the candidate is less than two or fails to divide the current integer, report failure; otherwise divide by it and repeat until the quotient is one. Cap the procedure at $n$ stages and report failure if that cap is reached with a nontrivial quotient. On the event that every digit is correct, it returns the full prime factorization within the cap. There are at most $n^2$ queries, so a union bound gives failure probability at most $1/20$. Amplification, division and the total query length remain polynomial in $n$ on every execution.
\end{proof}

\section{The information in a description}

A uniformly random encoding of a group with $2^n$ elements has $\log_2((2^n)!)$ bits of entropy. Encodings specified by binary descriptions of length at most $s$ occupy at most $2^{s+1}$ possibilities. Their support therefore has probability at most
\[
\frac{2^{s+1}}{(2^n)!}
\]
under the uniform-encoding model. For polynomial $s$, this tends to zero. Thus an unrestricted description-based lower bound requires an argument that retains the given representation.

Similarly, an oracle table of length $N$ generated by a random description of at most $s$ bits has entropy at most $s$ when the description length is fixed, and at most $s+1$ when all lengths through $s$ are allowed. Its entropy deficit from the uniform table is consequently at least $N-s-1$. These counting statements quantify the distinction between an oracle distribution and a succinct family.
\par\endgroup

\par\smallskip\noindent\textit{Acknowledgement.}
ChatGPT assisted with mathematical arguments, calculations, figures and exposition.

\end{document}